\documentclass[11pt]{article}
\usepackage[letterpaper,margin=1in]{geometry}
\usepackage[T1]{fontenc}
\usepackage{lmodern,microtype,amsmath,amssymb,amsthm,booktabs,array}
\usepackage[hidelinks]{hyperref}
\hypersetup{pdftitle={Universal function evaluation by a 15-symbol 2-tag system},pdfauthor={Trevor Cappallo}}
\newtheorem{theorem}{Theorem}
\newtheorem{lemma}[theorem]{Lemma}
\newcommand{\bits}{\mathbb F_2}
\newcommand{\w}[1]{\mathtt{#1}}

\newcommand{\eps}{\varepsilon}
\begin{document}
\begin{center}
{\LARGE\bfseries Universal function evaluation by a\\[2pt]
15-symbol 2-tag system\par}
\vspace{.55em}{\large Trevor Cappallo\par}
\vspace{.35em}December 1, 2026
\end{center}
\begin{abstract}
We give fifteen fixed productions for an ordinary tag system with deletion
number two. Any program and input can be encoded in its initial word.
On a terminating computation a fixed decoder reads the result from the
current word before cleanup, after which the system halts at a single
letter. On a divergent computation it runs forever and the decoder stays
silent. We prove that the decoder cannot
fire early between simulated instructions. Lean checks local rewrite
and readout identities. The proof in the text connects these to an entire run.
\end{abstract}

\section{Fifteen productions}
An ordinary 2-tag system has one fixed production \(P(x)\) for each
letter \(x\). A word \(xyt\) takes the step \(xyt\to tP(x)\). The
queue is the entire configuration. An empty word or a singleton has no
successor. We write \(\mathrm{TS}(k,d)\) for alphabet size \(k\) and
deletion number \(d\).

For a nonempty word \(s\), let \(J(s)\) insert one \(\w r\) between
consecutive letters. Put \(U=\w{uruuruff}\) and
\(Z=J(\w{uu}(\w{fu})^7)\).
The following is the entire production table.
\[
\begin{array}{c@{\;\mapsto\;}l@{\qquad}c@{\;\mapsto\;}l@{\qquad}c@{\;\mapsto\;}l}
\toprule
\w a&\w{rrd}&\w g&\w{ij}&\w m&Z\\
\w b&\w{ahaa}&\w i&\w{ehee}&\w u&\w p\\
\w d&\w{bbrrr}&\w j&\w{rhke}&\w p&\w{lmlr}\\
\w e&\w g&\w k&\w{frgg}&\w h&\w h\\
\w f&\w r&\w l&U&\w r&\eps\\
\bottomrule
\end{array}
\]
\begin{theorem}\label{ordinary}
Fix an acceptable numbering \(e\mapsto\varphi_e\) of partial computable
functions \(\mathbb N\rightharpoonup\mathbb N\). There is a total
computable input word \(I(e,x)\) and a fixed total decoder of a single
word, with values in \(\mathbb N\cup\{\bot\}\). Run the displayed
system from \(I(e,x)\). If \(\varphi_e(x)=y\), some configuration
reports a value. The first report is \(y\), every later report also
equals \(y\), and the run subsequently halts at the singleton \(\w h\).
If \(\varphi_e(x)\)
is undefined, the run is infinite and every observation is \(\bot\).
\end{theorem}

Cocke and Minsky established universality at deletion number
two~\cite{CM}. De Mol derived a 150-symbol bound from a universal Turing machine~\cite[Section~3.3]{DM}. The table here gives an explicit upper bound of fifteen symbols with
natural halting and a value readable from a single word. The construction
uses ais523's three-phase controller and restart language~\cite{UT19,BP}.
Section~\ref{readout} defines the observer and proves that it recognizes
the simulated return. Section~\ref{universal} gives the input encoder.
Appendix~\ref{prime} works through a prime-finding program.

\section{A return value in the physical queue}\label{readout}
The output is the first value reported by this readout along the run.
On any single finite configuration the test terminates. It uses only the
current word.
\begin{enumerate}
\item Require every letter of the current word to belong to
\(\Gamma_C=\{\w b,\w i,\w j,\w r,\w l,\w m\}\).
\item Erase \(\w l,\w r\), replace each \(\w m\) by a mark, and replace
each \(\w b,\w i,\w j\) by a separator. Take the lengths \(n_1,n_2,n_3\)
of the first three nonempty runs of marks. Require all three to exist and
\((n_1,n_2)=(8,2)\).
\item Require \(n_3=2^k\) with \(k\ge5\) and \(k\equiv1\pmod4\).
Return \((k-5)/4\). A failed requirement returns no output.
\end{enumerate}
For example, third-run lengths 32 and 512 represent outputs zero and one.
The alphabet test and the two leading counts can be recognized by a finite automaton,
since both leading counts are fixed constants. On legal return
configurations the third run is a unary representation of \(2^{4y+5}\).
Counting that run and inverting the coding recovers \(y\).

\subsection*{Placing the result}
The source program has finitely many unbounded natural-number registers,
with a distinguished output register \(O\). Finishing the program enters
a fresh site \(J\) testing \(O\). Both branches lead to a sequence of
drains, which clears every register before a separate halt site is
entered. The return value is \(O\) \emph{on entry} to \(J\),
before the test or drains can change it. Only successful completion can
enter \(J\).

Appendix~\ref{source} implements this program with clocks, then with
increment and decrement instructions that restart their list on a failed
decrement. At the boundary for a site \(j\), its entry clock \(D_j\) is
the unique zero, all other entry clocks equal four, and its data clock
is \(V_j=2(x_{r_j}+1)\) for the tested register \(r_j\).
In particular, on entry to \(J\), \(D_J=0\) and \(V_J=2(y+1)\) where \(y=O\).
The corresponding clock values occupy restart cells \(v_{D_J},v_{V_J}\).

Add a fresh sampling cell \(\sigma\), initially zero. In the block that
advances all clocks one tick, insert \(+\sigma,-\sigma\) immediately
\emph{after} the last bulk clock decrement and \emph{before} the first
zero test. The increment always succeeds, and the adjacent decrement acts
on one and restores zero. Neither changes a clock or a flag. No other
instruction touches \(\sigma\). Put \(\sigma,v_{D_J},v_{V_J}\), in that
order, in the first three physical counter positions, relabeling the
remaining cells consistently.

\begin{lemma}[Return at an instruction boundary]\label{marked}
At completed restart-instruction boundaries the condition
\(\sigma=1,\ v_{D_J}=0\) occurs exactly once on a returning run and never on
a divergent run. At that boundary \(v_{V_J}=2(y+1)\).
\end{lemma}
\begin{proof}
The only boundary with \(\sigma=1\) in any tick is the one between the
two new instructions. The clock values there are the actual post-tick
vector. In particular no tentative additions or inverse lists from a
clock test are visible with \(\sigma=1\). Every zero of a clock
on this trajectory is a unique event (Appendix~\ref{source}). A zero
of the entry clock \(D_J\) therefore marks an arrival at \(J\).
Initialization starts one tick above the first boundary, which covers
immediate return. The drain sites have no edge back to \(J\), and the
final special tick has all clocks positive. Thus the marked tick occurs
exactly upon return. The data-clock identity gives the result.
\end{proof}

\subsection*{Excluding false matches between instructions}
At a completed instruction boundary a restart cell with value \(x\) occupies
\(B^{2^{2x+1}}\), where \(B=\w{lmlr}\). Each \(B\) contributes one
mark. Each intervening Command controller section contributes separators
and no marks. Hence the three lengths at the boundary in Lemma~\ref{marked}
are
\[
 2^{2\cdot1+1}=8,\qquad 2^{2\cdot0+1}=2,\qquad
 2^{\,2[2(y+1)]+1}=2^{4y+5}.
\]
Conversely, at any such boundary the first two counts \(8,2\) force
\(\sigma=1,\ v_{D_J}=0\).

\begin{lemma}[No premature output]\label{sound}
Before the marked boundary, and throughout a divergent computation, the
readout gives no output.
\end{lemma}
\begin{proof}
A sweep consumes the symbols present when it starts. At the start
of a Parity or Reset sweep the last symbol belongs to the final controller
section. In Parity that section ends in \(\w a\) or \(\w e\). In Reset it
ends in \(\w d\) or \(\w g\), also on a failed test. These letters lie
outside \(\Gamma_C\). That last old symbol remains until the sweep
finishes, so every proper intermediate configuration fails the alphabet test.

At the start of a Command sweep, there are at least 1024 controller
components before the first counter. At most the first virtual symbol
has been dropped. Every complete Command controller component produces
a word containing a letter outside \(\Gamma_C\) on either lane, as seen
in Appendix~\ref{components}. Such a letter has therefore been appended
before the sweep can delete any part of the first counter. Appended
letters remain behind the old prefix until the last deletion of the
sweep. Consequently a proper intermediate configuration that passes the
alphabet test has lost only leading controller symbols and has exactly
the same first three mark counts as at the start.
In fact at most one proper intermediate can pass. The first component is
\(\w{bbrrr}\), \(\w{ij}\), or \(\w{rij}\), possibly missing its first letter.
Only an intact \(\w{rij}\) begins with an unproductive read, and the next
read then sees \(\w j\), which appends a letter outside \(\Gamma_C\).

It remains to consider starts of Command sweeps. Each instruction uses
two rows, each comprising Command, Parity, and Reset sweeps.
Between the first and second rows every counter exponent is even:
the first row changes each incoming odd exponent by one, and a
failure is possible only on the second row. This also holds between the
two compensation rows. An even exponent cannot give the first count
\(8=2^3\). At initialization and compensation endpoints the sampling
cell is zero, since neither of its two adjacent instructions can cause a
restart. All other live pair endpoints represent completed instructions by
Appendix~\ref{live}. Lemma~\ref{marked} now excludes a premature match.
A proper intermediate repeating the marked counts can only repeat the
already available answer.
\end{proof}

After return, the cleanup also excludes a different answer (Appendix~\ref{cleanup}).

\section{Universality for partial functions}\label{universal}
For the numbering of Theorem~\ref{ordinary}, choose a universal tape interpreter~\cite{UTM}
on \((e,x)\) that runs forever when \(\varphi_e(x)\) is
undefined and otherwise finishes with its head at the beginning of
\(1^y\#\), where \(y=\varphi_e(x)\). Converting a finite returned answer
to unary with an end delimiter is an effective final tape routine,
including for \(y=0\).

Here is a fixed finite register implementation. Number the tape symbols
in base \(b\), with blank zero. Keep the current symbol in finite control
and encode the two sides of the head as natural numbers \(L,R\), nearest
cell least significant. Unrepresented far cells are blank. For a right
move after writing digit \(d\), replace \(L\) by \(bL+d\), take \(R\bmod b\)
as the new current symbol, and replace \(R\) by \(\lfloor R/b\rfloor\).
A left move interchanges the roles of the sides. To multiply by \(b\),
empty the old register into a scratch register with \(b\) increments
per unit, then transfer back. To divide, decrement to zero while cycling
through \(b\) finite control states, incrementing a scratch quotient on
each full cycle. Transfer back the quotient and read the remainder from
the control state. These loops use increments and conditional decrements.
Unconditional branches can be wired as successors of a test on a
permanently zero register. There are finitely many states and fixed \(b\).
At successful tape completion the program scans the unary marks,
incrementing a fresh \(O\) once for each, then enters \(J\) at the
delimiter. The initial \(L,R\), symbol and control label are computable
directly from the input tape encoding of \((e,x)\).

\begin{proof}[Proof of Theorem~\ref{ordinary}]
Compile this fixed program as in Appendix~\ref{source}, with the sampling
cell and cell ordering of Section~\ref{readout}. Compile its restart
instruction list into controller sections by Appendix~\ref{live}.
Place the encoded initial cell values between those sections. This defines a total computable input map \(I(e,x)\).
The program, controller sections, transition table and readout are fixed.
Only the initial data, including the initial clock configuration, depend
on \((e,x)\). All word lengths are finite and effective.

If \(\varphi_e(x)=y\), the program reaches \(J\) with \(O=y\).
Lemma~\ref{marked} and the run-length calculation give a tag word with readout \(y\). Lemma~\ref{sound} excludes an earlier
answer. The simulated return site has yet to execute. The subsequent
drains, special clock trigger and perfect halt lead to the terminal
letter \(\w h\) by Appendices~\ref{live}--\ref{source}.
A singleton admits no further step. The exclusion after return is proved
in Appendix~\ref{cleanup}. If \(\varphi_e(x)\) is undefined, \(J\) is
never reached. The compiler supplies infinitely many completed sweeps,
each containing literal tag steps, and Lemma~\ref{sound} excludes all
outputs. The observer neither changes the
queue nor controls termination.
\end{proof}

\appendix
\section{Sweeps of the production table}\label{components}
We derive the local identities used by the input construction.
For a word \(v\), write \(F_b(v)\) for the concatenation of the productions
at positions \(b,b+2,\ldots\), indexed from zero, with \(b\in\{0,1\}\).
Call \(b\) the \emph{lane}. A sweep processes all symbols present in the
queue when it begins. Maintain a virtual word \(V\) and a bit \(\delta\),
where the physical word is \(V\) with its first \(\delta\) symbols removed.
For \(V=X_1\cdots X_s\), the lane at component \(X_i\) is
\[
 b_i=\delta+\sum_{j<i}|X_j|\pmod2.
\]
If the sweep completes, the next virtual word is the concatenation of the
\(F_{b_i}(X_i)\), and the next offset is the final outgoing lane
\(\delta+|V|\pmod2\). Indeed, all complete old pairs are consumed first.
If the physical length is odd, its last symbol pairs with the first output
symbol already appended. This proves the formula, including the case in
which an entire leading singleton is missing. For odd physical length the
sweep completes exactly when some selected old symbol strictly before the
last old symbol has nonempty production. An even sweep always completes on
the nonempty words used below. We verify this productivity condition in both
the live computation and the cleanup.

The following table lists both projections of every controller component.
The subscripts \(C,P,R\) denote phases and \(Q\) denotes the exceptional
Reset word. A controller section consists only of memory cells \(M\) and
inverters \(I\), in a fixed order.
\[
\begin{array}{clcc@{\qquad}clcc}
\toprule
 &\text{word}&F_0&F_1&&\text{word}&F_0&F_1\\
\midrule
 I_C&\w{bbrrr}&I_P&I_P&
 M_{C,0}&\w{ij}&M_{P,0}&M_{P,1}\\
 I_P&\w{ahaa}&I_R&I_Q&
 M_{C,1}&\w{rij}&M_{P,1}&M_{P,0}\\
 I_R&\w{rrdrrd}&I_C&I_C&
 M_{P,0}&\w{ehee}&M_{R,0}&M_Q\\
 I_Q&\w{hrrd}&\w h&I_C&
 M_{P,1}&\w{rhke}&M_{R,1}&M_Q\\
 &&&& M_{R,0}&\w{gg}&M_{C,0}&M_{C,0}\\
 &&&& M_{R,1}&\w{frgg}&M_{C,1}&M_{C,0}\\
 &&&& M_Q&\w{hg}&\w h&M_{C,0}\\
\bottomrule
\end{array}
\]
Each entry follows by substituting the productions from Section~1. The only odd-width
controller words are \(I_C\) and \(M_{C,1}\). In particular every Parity
and Reset controller word passes its incoming lane to the next component.

Let \(B=\w{lmlr}\), \(C_t=B^{2^t}\), \(A=UU\),
\(E=\w{pprppr}\), and \(W=\w{pp}(\w{rp})^7\), with \(U,Z\) as in
Section~1. A counter in Command phase is the word \(C_t\).
For every \(n\geq0\) its increment uses the identities
\[
 F_0(B^n)=A^n,\qquad F_0(A^n)=F_1(A^n)=E^n,\qquad
 F_0(E^n)=F_1(E^n)=(BB)^n .
\]
Indeed both lanes of \(U\) produce \(\w{ppr}\). For a positive exponent
the decrement identities are
\[
 F_1((BB)^n)=(ZZ)^n,\qquad F_0((ZZ)^n)=F_1((ZZ)^n)=W^n,\qquad
 F_0(W^n)=B^n .
\]
All the repeated blocks have even width, so substitution for one copy
proves each identity for arbitrary \(n\). At exponent zero we have
\[
 F_1(B)=Z,\qquad |Z|=31,\qquad F_0(Z)=W,\qquad
 F_1(Z)=\eps,\qquad F_1(W)=B^8 .
\]
The odd positions of \(Z\), indexed from zero, all contain \(\w r\) and
produce nothing. Its even positions form \(\w{uu}(\w{fu})^7\), producing
\(W\). Thus an increment adds one to the exponent on either subsequent
lane. A decrement of a positive exponent subtracts one on an ordinary
lane-zero Reset. A decrement at exponent zero produces the only odd-width
counter intermediate, the Parity word \(Z\).

\section{A programmable controller section}\label{rom}
Make a logical cell from one memory cell followed by \(a\in\bits\)
inverters. If its physical Command bit is \(x\), write \(z=x+a\) for its
logical state. All bit arithmetic uses \(\bits\). On an ordinary
Command--Parity--Reset triple (Parity and Reset lanes zero throughout), a
cell with incoming Command lane \(u\) emits lane \(v=u+z\), and its new
logical state is \(v\). Indeed its memory changes to \(x+u\), and its
inverter count is constant. After an odd Reset all physical bits are zero
and the logical state vector is the vector of flags \(a\).

\begin{lemma}[Finite stream synthesis]\label{synth}
Given \(N\) incoming bits and \(N\) desired outgoing bits, one can choose
\(N\) flags so that a freshly reset chain of \(N\) cells realizes the
desired stream under ordinary updates.
\end{lemma}
\begin{proof}
For one column of the computation start with carry \(u\) and scan the
cells left to right. Each next state is the sum of the old state and the
carry; this next state becomes the new carry. For fixed \(u\) the state
update is invertible: if the new states are \(v_1,\ldots,v_m\), the old
states are \(u+v_1,v_1+v_2,\ldots,v_{m-1}+v_m\). An empty chain passes
its input unchanged.

Induct on \(N\), with \(N=0\) immediate. Write the first prescribed output
as \(y_0\). For the remaining \(N-1\) times program an inner chain of
\(N-1\) cells at time one to emit \(y_t+y_{t-1}\), \(1\le t<N\), on the
given suffix of the input. Invert its first update using the specified
input at time zero. This determines its initial flags and its first output
\(b\). Append a cell with flag \(b+y_0\). Its first output and next state
are both \(y_0\). Thereafter its next output is
\((y_t+y_{t-1})+y_{t-1}=y_t\). This is a terminating constructive
recursion. The proof gives both the length of the synthesized chain and its output.
\end{proof}

An even number of additional inverters at the end of a section leaves all
its Command outputs unchanged and affects no memory cell in it. These
inverters count as individual components when cleanup begins.

\section{Encoding a restart program}\label{live}
We use the numerical form of ais523's Brainpocalypse II \cite{BP}.
There are \(q\ge1\) cells with natural-number values and a finite list of
instructions \(+i,-i\). An increment advances to the next instruction.
A decrement of a positive value subtracts one and advances. At zero it
sets the cell to one and restarts at the first instruction. Falling off
the list with all cells zero is a \emph{perfect halt}. Appendix~\ref{source}
constructs instances which either perfect-halt or run forever.

Encode source value \(x\) by \(C_{2x+1}\) and add one extra counter \(H\)
of source value zero. In physical order put a controller section before
each of the \(q+1\) counters and one more section after \(H\). All memory
cells initially have physical bit zero. The initial word is this virtual
Command word with its first symbol removed, hence \(\delta_C=1\).
The exponents encode the specified initial vector directly.

The compiler programs one pass, starting after initialization or restart.
Each row below is one triple of sweeps. A counter lane is 0 for increment
and 1 for decrement. The last column is the lane leaving the last section
at Command, hence the offset at the start of Parity. For an instruction,
``other'' includes \(H\).
\[
\begin{array}{lcccc}
\toprule
\text{row}&\delta_C&\text{target}&\text{other counters}&\delta_P\\
\midrule
\text{initial compensation, first}&1&1&1&0\\
\text{initial compensation, second}&0&0&0&0\\
+i,\ \text{first}&0&0&1&0\\
+i,\ \text{second}&0&0&0&0\\
-i,\ \text{first}&0&1&1&0\\
-i,\ \text{second}&0&1&0&0\\
\text{terminal setup}&0&1&1&0\\
\text{terminal pulse (target }H\text{)}&0&1&0&1\\
\bottomrule
\end{array}
\]
This table prescribes actual lanes on both sides of each section: the first
incoming bit is \(\delta_C\), each interior edge is the lane of its adjacent
counter (all Command counter widths are even), and the last outgoing bit
is \(\delta_P\). After the pulse append two fictitious all-zero rows.
The first fixes the width of the surviving suffix and the second keeps
the stream length \(N\) even. These two rows only prescribe bits for the controller compiler.
Apply Lemma~\ref{synth} independently to the incoming and outgoing streams
of each section, then concatenate the sections with the encoded counters.
On a live prefix their adjoining lanes agree by induction from left to
right.

Choose the component counts modulo 2048, in physical order, as follows:
the first section has residue 1980, each section before a subsequent
ordinary counter has residue 1024, the section before \(H\) has residue
2046, and the section after \(H\) has residue 2025. This is always possible.
At the first row each freshly reset section has width parity equal to its
number of flags modulo two (counting flags equal to one). Its required
width is even except in the last section, where the lane goes from one
to zero. The component count is \(N+\sum a\), with \(N\) even. Each count
therefore already has the parity of its required residue. Append pairs
of inverters to attain the residue. Every section then contains at least
1024 components.

\begin{lemma}[Live passes and restarts]\label{sim}
From the prescribed input, before falling off the instruction list the
compiled triples implement the specified source control and exponents.
Every failed decrement returns to the same reset controller configuration
and first row, with the prescribed new source values.
\end{lemma}
\begin{proof}
Initially the counters have odd exponents, hence at least one. The two
compensation rows decrement and increment all exponents, restoring them.
For an ordinary source instruction the target receives two increments or
two decrements; every other counter receives decrement then increment.
The first decrement of an instruction is always legal at the exponent
level. An exponent can underflow only at the second decrement of the
unique target of \(-i\).

In the absence of underflow the Parity offset is zero and every Parity
component has even width. Thus every Parity lane and every Reset lane
is zero. All Reset widths are even, so the next Command offset is zero.
The local projections implement the prescribed arithmetic and the
ordinary controller update of Appendix~\ref{rom}.

On underflow, the Parity offset is still zero, but the target's odd word \(Z\) changes the lane from zero to one at its right. It emits \(W\).
Reset starts with offset one and all its component widths are even.
Every memory cell therefore clears on its odd Reset lane, whether it
received an ordinary Reset word or \(M_Q\). Every inverter returns to
\(I_C\). The failing counter becomes \(B^8=C_3\), encoding one, and
all other counters complete the compensating increment on that same odd
lane. The new Command offset is one. Thus the physical configuration
is precisely a new pass with the correct values. This proves the claim
by induction, including arbitrarily many restarts.

In every phase the controller table gives a nonempty projection on both
lanes for every controller word, including the exceptional words.
The last section has at least 1024 components. Any interior component
therefore lies wholly after the possibly missing first symbol and strictly
before the last old symbol. It supplies productive output in time to
complete each odd sweep. This applies on ordinary rows, failed rows,
and the terminal setup and pulse, including their Reset sweeps.
\end{proof}

\begin{lemma}[Entry to cleanup]\label{entry}
If the source perfect-halts, the terminal pulse produces, with zero offset,
\[
 h^{1980+2048a_0} C_1
 \prod_{i=1}^{q-1} (h^{1024+2048a_i} C_1)
 \;h^{2046+2048a_p} T. \tag{1}\label{entryword}
\]
Here and below \(h=\w h\). The \(a\)'s are nonnegative, and \(T\) is an
even-width word of \(2025+2048a_t\) Command controller components.
\end{lemma}
\begin{proof}
Falling off the compiled list follows the special clock tick and its
suffix, which clears every source cell (Appendix~\ref{source}). Thus all
ordinary counters and the untouched \(H\) start the setup with exponent one. Setup reduces
each to exponent zero. The pulse increments the ordinary counters and
decrements \(H\), so only \(H\) contributes the odd-width Parity word \(Z\).
Parity starts on lane one. All controllers before \(H\) take their
exceptional branch. The odd lane of \(Z\) emits nothing and its odd width flips the lane to zero,
so the last section takes its ordinary Parity branch. Reset starts on
lane zero, and all Reset widths are even. The exceptional words each emit
one \(h\), the ordinary counters complete the increment to \(C_1\), and
the last section makes its ordinary memory update. The halt counter has
disappeared. The new offset is zero.

The last section's \emph{own} state now agrees with its programmed
ordinary trajectory after the pulse: its incoming Command lane on the
pulse was the prescribed one and its Parity and Reset lanes were both
zero. In the first fictitious row its prescribed incoming and outgoing
bits are both zero. Their difference is its Command width parity, even
regardless of the actual incoming lane in cleanup. This proves the
assertion about \(T\); the counts follow from the padding construction.
\end{proof}

\section{Natural termination from the entry word}\label{cleanup}
The residues in \eqref{entryword} are the physical section residues of the
UT19 compiler \cite{UT19}. The following calculation for the production table supplies
the needed termination theorem without invoking a correctness claim about
that compiler.

\begin{lemma}\label{mortal}
Every word of the form \eqref{entryword} reaches a nonempty word over
\(\{h\}\) in eleven sweeps, then halts at length one.
\end{lemma}
\begin{proof}
Track the first \(h\)-run \(F\), each middle run \(M\), and the run \(S\) immediately before the terminal controller word.
The table gives the physical lengths of the runs immediately before each sweep.
In the first and middle columns \(a\) is that run's own lift. The words
inside the counter positions are the corresponding increment or decrement
intermediates of Appendix~\ref{components}. \(Q(T)\) has one exceptional word for each
component of \(T\).
\begin{center}
\small\setlength{\tabcolsep}{4pt}
\begin{tabular}{@{}rllll@{}}
\toprule
Sweep & Counter position & \(F\) & Each \(M\) & \(S\) or remaining suffix\\
\midrule
0 & \(C_1\) & \(1980+2048a\)&\(1024+2048a\)&\(2046+2048a_p\), then \(T\)\\
1 & increment, Parity & \(990+1024a\)&\(512+1024a\)&\(1023+1024a_p\), then Parity \(T\)\\
2 & increment, Reset & \(494+512a\)&\(256+512a\)&\(512+512a_p\), then \(Q(T)\)\\
3 & \(C_2\) & \(247+256a\)&\(128+256a\)&\(2281+256a_p+2048a_t\)\\
4 & decrement, Parity & \(124+128a\)&\(64+128a\)&\(1140+128a_p+1024a_t\)\\
5 & decrement, Reset & \(62+64a\)&\(32+64a\)&\(570+64a_p+512a_t\)\\
6 & \(C_1\) & \(31+32a\)&\(16+32a\)&\(285+32a_p+256a_t\)\\
7 & decrement, Parity & \(16+16a\)&\(8+16a\)&\(142+16a_p+128a_t\)\\
8 & decrement, Reset & \(8+8a\)&\(4+8a\)&\(71+8a_p+64a_t\)\\
9 & \(C_0\) & \(3+4a\)&\(2+4a\)&\(36+4a_p+32a_t\)\\
10 & odd word \(Z\) & \(1+2a\)&\(1+2a\)&\(18+2a_p+16a_t\)\\
11 & absent &\multicolumn{3}{l}{a single nonempty \(h\)-run}\\
\bottomrule
\end{tabular}
\end{center}
An \(h\)-run of length \(m\) entered on lane \(b\)
produces \(\lfloor(m+1-b)/2\rfloor\) letters \(h\). Add \(m\) modulo two
to the incoming lane before processing the next block. If the total old
length is odd, subtract one additional \(h\) from the first output run.
These three arithmetic rules and the displayed projections give the table
in physical coordinates. In particular the additional subtraction occurs
on \(1\to2\), \(8\to9\), and \(9\to10\). On row 0 all counters increment.
On row 1 the run \(S\) is odd, sending all of Parity \(T\) into its
exceptional branch. On row 2 the prefix before \(Q(T)\) is even, so its
\(2025+2048a_t\) components each emit one \(h\). Rows 3, 6, and 9
decrement all counters because \(F\) is odd and all \(M\)'s are even.
Every intervening counter word before row 10 has even length.
On rows 5 and 8, \(F\) and every \(M\) are even, so each decrement
Reset block \(W\) is entered on lane zero and contributes one \(B\).

On row 10 each odd run \(h^{2b+1}\) is followed by \(Z\).
Each such pair of words has even total width, so the run begins on lane
zero and \(Z\) begins on lane one. Since \(F_1(Z)=\eps\), every counter
vanishes. The final run has even length. After the sweep the length is \((1+a_0)+\sum_{i=1}^{q-1}(1+a_i)+9+a_p+8a_t>0\).
All odd-length sweeps here have an initial productive \(h\) before their
last old symbol, so every calculated transition is literal. On a unary
word each step reduces length by one because \(P(h)=h\).
\end{proof}

The same analysis rules out a different answer later. The joint flag
condition never recurs in the drains. At terminal setup the sampling
cell has value zero, and between setup and pulse its exponent is zero.
After the pulse the cleanup word starts with \(\w h\), outside
\(\Gamma_C\). Every cleanup sweep in Appendix~\ref{cleanup} starts with
at least one \(\w h\), and its first step appends an \(\w h\) that stays
in the queue until the sweep ends. The next sweep again starts with
\(\w h\). The final unary words also contain \(\w h\).

\section{Compiling register computation, return, and cleanup}\label{source}
A finite normalized program has a finite list of natural-number registers.
A site \(j\) tests \(r_j\). On a positive value it subtracts one; at zero
it leaves that register unchanged. Each branch adds a fixed nonnegative
vector and selects a successor. An increment or unconditional jump can
test a fresh, permanently zero register on its zero branch.
This implements the register instructions of Section~\ref{universal}.

Route successful completion through a fresh site \(J\) testing \(O\).
Both successors of \(J\) lead to the first drain and add nothing. For each
register, a drain tests it, loops on the positive branch and advances on
the zero branch. After all drains, enter the distinct halt site
\(h_*\). All registers there are zero. If the starting program has
already returned, initialize at \(J\). The clock and restart construction
below follows ais523~\cite{Waterfall,BP}.

\paragraph{Clock implementation.}
Clocks hold natural values. Between events they all decrease at unit
speed. At a unique zero clock add the nonnegative row indexed by that
clock to the whole vector before continuing. At \(h_*\) we stop this
abstract computation. We shall see that every reached zero is unique.
For each test site \(j\) use an entry clock \(D_j\), a race clock \(S_j\),
and a data clock \(V_j\). There is one extra entry clock \(D_{h_*}\).
At the boundary for site \(j\), require
\[
 D_j=0,\quad D_k=4\;(k\ne j),\quad S_k=1,\qquad
 V_k=2(x_{r_k}+1).
\]
The same convention describes the halt boundary. Initialize the clocks
one tick above the desired first boundary. The separate data clock for
every test site permits different branches at sites testing the same
register.

The row for \(D_j\) adds 7 to \(D_j\) and 3 to other entry clocks, 2 to
\(S_j\) and 6 to other race clocks, and 0 to \(V_j\) and 2 to other
data clocks. The entry clocks are now all 7. The selected race clock
is 3, the others 7. For a zero tested value \(V_j=2\) fires after two
ticks; otherwise \(S_j=3\) fires after three. All other data clocks
are at least 4.

Write \(k_*\) for the chosen successor, and \(a(r)\) for the number of
increments to register \(r\) on its branch. Both branch rows add 0 to
\(D_{k_*}\), 4 to each other entry, 5 to \(S_j\), and 1 to the other
race clocks. Their additions to the data clocks are
\[
\begin{array}{c|ccc}
 & k=j & k\ne j,\ r_k=r_j & r_k\ne r_j\\ \hline
 S_j\text{ (positive)} &5&3&5\\
 V_j\text{ (zero)} &7&5&5
\end{array}
\quad\text{plus }2a(r_k)\text{ in each column.}
\]
For a positive branch four more ticks take the target entry to zero.
Over the seven ticks the selected data clock changes by
\(0+5-7=-2\), sibling copies by \(2+3-7=-2\), and unrelated data by
\(2+5-7=0\), before branch additions. For a zero branch five more ticks
again give seven overall. The selected data change is \(0+7-7=0\);
every other data change is \(2+5-7=0\). Entry and race clocks return to
the displayed boundary values in each case. At the endpoint all clocks
other than the target are positive, hence no earlier tie is possible on
the final countdown. This proves the simulation for every register vector and any finite number of registers.

\paragraph{Restart implementation of the clocks.}
Number the clocks \(i\), let \(A_i\) be their trigger rows, and write
\(h_0\) for the index of \(D_{h_*}\). For every nonterminal \(i\) the
diagonal entry \(A_{ii}\) is positive. At \(h_0\) use the special row
which adds 2 to every clock. The restart program uses value cells \(v_i\)
initialized to the positive initial clock values, flags \(z_i=1\), and
a marker \(p=1\), and the independent sampling cell \(\sigma=0\). The physical cell order begins \(\sigma,v_{D_J},v_{V_J}\). The program is the following finite list; repetitions
and loops over indices are expanded when constructing it.
\begin{enumerate}
\item Decrement \(p\).
\item For each \(i\), let \(L_i\) be a list of increments with
      \(A_{ij}-[i=j]\) copies of \(+v_j\) for each \(j\).
      For the special row include two additional increments of \(p\).
      Emit \(L_i,\ -z_i,\ +z_i,\ L_i^{-1}\), where the inverse undoes the
      increments in reverse order.
\item Emit \(-v_i\) for every \(i\), then \(+\sigma,-\sigma\). For each \(i\), emit
      \(-z_i,-v_i,+v_i,+z_i\). Emit \(-p\).
\item In the final suffix decrement every flag once and each \(v_i\)
      exactly \(c_i^*+1\) times, where \(c^*\) is the halt boundary
      vector. It is known at compile time since all registers have been
      drained.
\end{enumerate}
On an ordinary pass the leading decrement consumes \(p=1\).
A positive flag makes its test block the identity, since every tentative
increment is undone. Every bulk decrement in step 3 starts with
\(v_i\geq1\). This holds initially and after a tick whose scan finds no
zero. When the scan finds the unique zero, the pending flag forces a
restart before another bulk decrement. The trigger row restores the
zero clock to a positive value because its diagonal entry is positive,
and all its other entries are nonnegative. This also holds for the
special row. Thus step 3 advances one clock tick. If all values remain
positive, its tests restore each flag and value, and the final decrement
of \(p=0\) restarts and sets \(p=1\). If a clock \(i\) has just reached
zero, the test leaves \(z_i=0\), changes \(v_i\) from zero to one,
and restarts before the final decrement of \(p\). The leading decrement
at \(p=0\) first causes one empty restart, then consumes the restored
marker. Now the pending test block leaves \(L_i\) in force and resets
\(z_i\) to one via its failed decrement. The subtracted diagonal unit is
precisely the unit previously added to \(v_i\). All flags have been
restored and the true row has been applied. For an ordinary trigger
there is again one empty marker restart before the next tick. All inverse
lists are executed only after their matching increments, so none of those
decrements can fail.

For the special trigger the pending block instead leaves \(p=2\).
The next leading decrement leaves it one. After the tick all clock values
are \(c_i^*+1>0\), all flags are one, and the final decrement of \(p\)
succeeds, leaving zero. The sampling cell is already zero. The suffix clears every cell and
falls off the list. Only the special trigger permits that last marker
decrement to succeed. Every ordinary tick and trigger uses finitely many
restart instructions, with seven clock ticks per normalized machine instruction. Consequently a nonhalting machine produces an infinite
restart computation and a halting machine produces a perfect halt.

The restart computation just constructed consequently has a perfect halt
after return and an infinite run on divergence. Its instruction list and
initial cell values are inputs to Appendix~\ref{live}. Lemmas~\ref{sim},
\ref{entry}, and \ref{mortal} implement those two outcomes as a tag run
ending at \(\w h\) and an infinite tag run, respectively. On the way
to a perfect halt, the post-tick mark described in Section~\ref{readout}
is attained before the drain sequence.

\section{A worked example: the next prime}\label{prime}
Let \(f(n)\) be the least prime strictly greater than \(n\).
Use the following fixed register program with input and output in \(C\).
All scratch registers initially contain zero. Each division in the
pseudocode is implemented by repeated subtraction.
\begin{quote}\ttfamily
\begin{tabbing}
xxxx\=xxxx\=xxxx\=xxxx\=\kill
\(C\gets\max(2,n+1)\)\\
repeat:\\
\> \(D\gets2\)\\
\> repeat:\\
\>\> compute the quotient and remainder of \(C\) by \(D\)\\
\>\> if the remainder is positive: \(D\gets D+1\); continue the inner loop\\
\>\> if the quotient is one: return \(C\)\\
\>\> \(C\gets C+1\); restart the outer loop
\end{tabbing}
\end{quote}
When \(2\le D<C\) divides \(C\), the quotient is at least two, so the
program discards a composite candidate. If the first divisor reached is
\(D=C\), every integer from 2 through \(C-1\) has failed to divide it,
so \(C\) is prime. Each trial terminates and the candidates increase
until the next prime.

Here is the translation used by \texttt{prime\_example.py}. Copy \(C\)
to a remainder register \(R\) and clear \(Q\), the count of completed
subtractions. For each attempt copy \(D\) to a countdown register \(K\).
Decrement \(K\) and \(R\) in pairs. If \(R\) runs out while a unit of
\(K\) is still required, the current divisor fails. If \(K\) runs out
first, test \(R\). A positive \(R\) is restored after the test; increase
\(Q\) and try another subtraction. If \(R=0\), division is exact and the
quotient is \(Q+1\). A copy uses one scratch register to restore the
source. An unconditional jump increments a zero scratch register and
immediately decrements it on the positive branch. The resulting list
has 57 increment or conditional-decrement instructions.

For \(n=3\) the source executes 732 instructions. The five divisions are
\[
\begin{array}{rrrrl}
\toprule
C&D&\text{quotient}&\text{remainder}&\text{next action}\\
\midrule
4&2&2&0&\text{discard 4}\\
5&2&2&1&\text{try 3}\\
5&3&1&2&\text{try 4}\\
5&4&1&1&\text{try 5}\\
5&5&1&0&\text{return 5}\\
\bottomrule
\end{array}
\]
The input compiler places this program and its initial values in a
single finite tag word. We can identify a literal step without printing
that word. The first virtual controller cell begins in \(\w{ij}\), and
initialization drops its \(\w i\). Thus the actual input begins
\(\w j\,z\,t\) for a letter \(z\) and tail \(t\). Its first step is
\(\w j\,z\,t\to t\,\w{rhke}\), directly from the production table.

At the marked return, the three sampled cells have values \(1,0,12\),
since \(V_J=2(5+1)\). Their physical counter words are
\(B^8,B^2,B^{33\,554\,432}\), with controller words separating them
and \(B=\w{lmlr}\). Each copy of \(B\) supplies one mark. The observer
reads the third count as \(2^{25}\) and reports \((25-5)/4=5\).
Cleanup eventually reaches \(\w{hhh}\to\w{hh}\to\w h\). We executed the
register trace; the return snapshot and the final segment of its tag
trajectory follow from the theorem.

\paragraph{Sources and verification.}
The restart language, clocks, and three-phase controller derive from
ais523~\cite{UT19,Waterfall,BP}. The supplement contains the production
table, register compiler, decoder, and the prime program. Lean~4.35.0
checks the controller projections, counter identities for arbitrary
multiplicities, finite-stream synthesis, pair consumption, unary
termination, and recovery of every output at the designated snapshot.
The global simulation, timing of that snapshot, and exclusion of
premature reports are proved in the text. One executable check inspects
every configuration of a smaller returning tag run with a failed
decrement. Its first report is one at step 974233, and it halts at
step 1844087. A second check verifies the affine run lengths for all
eleven cleanup sweeps.
OpenAI Codex assisted with the construction, manuscript, and code.
Claude Opus 5.5 and Gemini 4 Neon independently examined the readout argument.
\href{https://github.com/cappallo/ts16-tag-system/tree/90a3c60d4809b12dec7ca59255f2ad7c580aea4e/universal-15}{Archived Lean and Python supplement}.


\begin{thebibliography}{9}\small\setlength{\itemsep}{2pt}
\bibitem{CM} J. Cocke and M. Minsky, Universality of tag systems with
\(P=2\), \emph{J. ACM} 11 (1964), 15--20.
\href{https://doi.org/10.1145/321203.321206}{doi:10.1145/321203.321206}.
\bibitem{DM} L. De Mol, On the complex behavior of simple tag systems:
An experimental approach, \emph{Theoretical Computer Science} 412
(2011), 97--112. \href{https://biblio.ugent.be/publication/8757914}{Ghent University record}.
\bibitem{UTM} O. Goldreich, \emph{Computational Complexity: A Conceptual
Perspective}, Chapter~1, Section on the universal Turing machine.
\href{https://www.wisdom.weizmann.ac.il/~oded/CC/bc-1.pdf}{Author's chapter}.
\bibitem{UT19} ais523, UT19, public construction and
Brainpocalypse II to UT19 compiler, 2023.
\href{https://esolangs.org/w/index.php?title=UT19&oldid=154545}{Fixed revision of the construction}.
\bibitem{Waterfall} ais523, The Waterfall Model.
\href{https://esolangs.org/w/index.php?title=The_Waterfall_Model&oldid=169710}{Language specification}.
\bibitem{BP} ais523, Brainpocalypse II.
\href{https://esolangs.org/w/index.php?title=Brainpocalypse_II&oldid=172507}{Language specification and Waterfall reduction}.
\end{thebibliography}
\end{document}